\documentclass[11pt,a4paper,twoside,onecolumn]{article}
\usepackage[T1]{fontenc}
\usepackage[width=145mm,height=229mm,centering,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,booktabs,xcolor,fancyhdr,needspace}
\usepackage{array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf,labelsep=period,margin=1em]{caption}
\definecolor{ink}{HTML}{213E58}
\definecolor{copper}{HTML}{99451C}
\definecolor{CrossRef}{HTML}{174CA0}
\definecolor{CitationGreen}{HTML}{006955}
\definecolor{ExternalLink}{HTML}{802F3E}
\definecolor{ProofLink}{HTML}{693A90}
\usepackage[colorlinks=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Samuil Petkov},pdftitle={Two Ladder Families of Facets of the Holographic Entropy Cone},
pdfsubject={Holographic entropy inequalities},
pdfkeywords={Holographic entropy cone, facet inequalities, minimum cuts, weighted stars, Lean},
linkcolor=CrossRef,citecolor=CitationGreen,urlcolor=ExternalLink,filecolor=ProofLink,pdfborder={0 0 0}}
\providecommand{\proofhref}[2]{\href{#1}{\textcolor{ProofLink}{#2}}}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.4ex \@plus -.5ex \@minus -.2ex}{1.15ex \@plus .2ex}
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-1.95ex \@plus -.4ex \@minus -.2ex}{.7ex \@plus .2ex}
  {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\renewcommand\maketitle{%
  \thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{19.5}{23.5}\selectfont\bfseries\@title\par}
  \vspace{13pt}
  {\large\@author\par}
  \vspace{4pt}
  {\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
  \vspace{5pt}
  {\small\@date\par}
  \endgroup\vspace{16pt}}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt}
   \item\relax\small\noindent\textbf{Abstract.}\enspace\ignorespaces}
  {\par\medskip\noindent\textit{Mathematics Subject Classification (2020).}\enspace
   Primary 52B05. Secondary 05C22, 81P17.\par
   \smallskip\noindent\textit{Keywords.}\enspace
   Holographic entropy cone, facet inequalities, minimum cuts, weighted stars.
   \end{list}\vspace{4pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\HEC}{\mathrm{HEC}}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\title{Two Ladder Families of Facets of the\\ Holographic Entropy Cone}
\author{Samuil Petkov}
\date{21 December 2026}
\maketitle
\begin{abstract}
Dayawansa constructed two families of inequalities for the holographic entropy cone from the graph $K_{2,4}$. We prove that both define facets for every number $N\geq6$ of parties. The inequalities coincide for six, seven and eight parties. For every $N\geq9$ they are inequivalent under relabelling and positive rescaling. To prove the facet property, we determine a linear functional up to scale from the weighted stars on which it vanishes. We expand the star entropies in parity functions. Along each ladder, three selected sites suffice to eliminate one parity coefficient. The remaining calculation has size independent of $N$. Lean verifies the discrete statements, including uniqueness of the integer normal. We give the arguments for real weights and real rank separately.
\end{abstract}

\section{The question}

We use the graph description of the static holographic entropy cone, motivated by the Ryu--Takayanagi prescription~\cite{Ryu:2006bv,Bao:2015bfa}. For $N$ parties, take a finite undirected graph with nonnegative edge weights and boundary vertices labelled by
\[
 P=\{1,\ldots,N,O\}.
\]
The extra label $O$ is the purifier. For $X\subseteq P$, let $S(X)$ be the minimum weight of a cut separating the boundary labels in $X$ from those outside $X$. Since $S(X)=S(P\setminus X)$ and $S(\varnothing)=0$, we need only the $d=2^N-1$ nonempty subsets of $[N]$. The cone $\HEC_N$ is generated by these vectors.

A valid inequality defines a \emph{facet} if the entropy vectors attaining equality span a hyperplane of dimension $d-1$. This requires 62 independent vectors for six parties and 4094 for twelve. We determine the normal to this hyperplane up to scale.

The five-party classification~\cite{HernandezCuenca:2019wgh} and work on infinite families~\cite{Czech:2023xed,Czech:2024rco,Bao:2024vmy} illustrate two ways of studying its facets. Here we fix a construction and vary the number of parties. Dayawansa~\cite[Sec.~5.3 and Table~5]{Dayawansa:2026hec} reported ranks through $N=9$ for two ladder constructions based on $K_{2,4}$. We address the part of his first open problem concerning these two families. The separate question about other caps for $K_{2,3}$ remains outside our result.

A \emph{star} has one central vertex and arms of weights $w_i\geq0$ at the labels $i\in P$. Write $w(X)=\sum_{i\in X}w_i$. Placing the centre on either side of the cut gives
\[
 S_w(X)=\min\{w(X),w(P\setminus X)\}.
\]
A zero weight means that the arm is absent. Write $K_M$ for the star entropy with unit arms exactly on $M$. A two-arm star is a Bell pair. We call an inequality \emph{superbalanced} if it vanishes on all Bell pairs, including those meeting $O$~\cite{He:2019ttu,He:2020xuo,Hernandez-Cuenca:2023iqh}.

\begin{theorem}\label{thm:main-facets}
Let $N=6+k$ with $k\geq0$. The two functionals $Q_2,Q_3$ of Section~\ref{sec:defs} define superbalanced facets of $\HEC_N$. Each has $22+2k$ nonzero coefficients with greatest common divisor one. Stars with nonnegative integer weights on which $Q_r$ vanishes span its entire real kernel.
\end{theorem}

\begin{theorem}\label{thm:main-separation}
The functionals agree for $k\leq2$. For $k\geq3$, no permutation of $P$ and no positive real rescaling takes one to the other. On any four-arm unit star both functionals take values in $\{0,2,4\}$.
\end{theorem}

\section{The two inequalities}\label{sec:defs}

We give both families by a single formula. Juxtaposition denotes union, so $34$ means $\{3,4\}$. A single digit in an argument stands for the corresponding singleton. Start with six base parties. Place the next $k$ parties cyclically on $r$ ladders, where $r=2$ or $3$, by taking
\[
 a_t=7+rt,\qquad b_t=8+rt,\qquad c_t=9+3t\quad(r=3).
\]
Indices start at zero and stop as soon as the party exceeds $N$. In the two-ladder case the $c$ sequence is empty. Write $U_t=\{a_j:j\geq t\}$, $V_t=\{b_j:j<t\}$ and $D_t=\{c_j:j\geq t\}$, including only existing sites. Define
\[
 A=1U_0,\quad B=2V_k,\quad C=3D_0,\quad P_t=2V_t,\quad Z_t=56U_tD_t .
\]
Thus $P_t$ grows as $t$ increases, while $U_t$ and $D_t$ shrink. The base terms on the two sides are
\begin{align*}
 L_0={}&\sum_{i=1}^{4} S(iZ_0)+S(C4)+2S(AB5)\\
       &+S(ABC6)+S(AB46)+S(AC46)+S(BC46),\\
 R_0={}&2S(Z_0)+S(A)+S(B)+S(C)+S(4)+S(A5)+S(B5)\\
       &+S(AB6)+2S(C46)+S(ABC46)+S(ABC56)+S(AB456).
\end{align*}
Each new site contributes a difference of two entropies. With each sum running over the existing sites of its indicated type, set
\begin{equation}\label{eq:def}
\begin{aligned}
 Q_r(S)={}&L_0-R_0\\
 &+\sum_{a_t}\bigl[S(56U_{t+1}P_t C4)-S(56U_tP_t C4)\bigr]\\
 &+\sum_{b_t}\bigl[S(Z_{t+1}P_{t+1})-S(Z_{t+1}P_t)\bigr]\\
 &+\sum_{c_t}\bigl[S(56AP_tD_{t+1}4)-S(56AP_tD_t4)\bigr].
\end{aligned}
\end{equation}
The inequality is $Q_r(S)\geq0$. For example, at $N=9$ the two-ladder assignment is $a_0,b_0,a_1$, while the three-ladder assignment is $a_0,b_0,c_0$. The term $S(C4)$ is then $S(34)$ in the first family and $S(349)$ in the second.

To check distinctness, intersect every argument with the six base labels. The base terms have distinct traces. The three step types have traces $23456$, $256$ and $12456$. Only the latter two coincide with base traces. The $b$ steps omit $a_0$, whereas $2Z_0$ contains it whenever there is a $b$ step. The $c$ steps contain $a_0$ and all $a$ sites, as does $AB456$, but each $c$ step omits at least $b_t$ from $B$. Within a step the two terms differ at its own site. Distinct $a$ or $c$ steps have different $P_t$, and distinct $b$ steps have different $U_{t+1}$ because another $b$ requires a new $a$. In particular $C4$ has coefficient one. This proves the support and primitivity assertions.

\subsection{Validity on graphs}

We recall the contraction argument~\cite{Bao:2015bfa,Dayawansa:2026hec}. Choose a minimum cut for every positive term. Each vertex receives the bit string of its memberships in those cuts. A map from these strings to the strings for the negative terms suffices if it has the prescribed values at the boundary and does not increase weighted Hamming distance. Indeed, applying the distance bound at both ends of each edge and summing with the edge weights bounds the cost of the resulting cuts. Minimizing each of them can only decrease that cost.

Here the map passes a state between successive groups of bits. The six states are the vertices of $K_{2,4}$, with distance $\phi$ equal to one across the parts and two between distinct states in the same part. This metric is not a weighted sum of cut metrics~\cite{DezaLaurent:1997}. On two vertices from one part and three from the other, the sum of within-part distances is eight and the cross sum is six. If a cut puts $i$ of the two vertices and $j$ of the three on one side, its cross sum minus its within-part sum is $(i-j)(i-j+1)\geq0$.

The initializer reads four bits and emits two. Each step reads and emits $r$ bits. The final map, called the cap, uses the last state and six more input bits to emit twelve bits. For two inputs to a step, let $s,s'$ be the incoming states, $t,t'$ the outgoing states, and $u,u'$ and $v,v'$ their input and output strings. The finite tables satisfy
\[
 d_H(v,v')+\phi(t,t')\leq d_H(u,u')+\phi(s,s').
\]
The corresponding end inequalities omit the incoming or outgoing potential, and the cap counts its doubled input twice. Summation cancels the internal potentials. The table checks and the boundary assignments for~\eqref{eq:def} are in \code{K24Metric} and the two ladder modules. A partial final block has identical unused terms on the two sides. Cancellation gives exactly~\eqref{eq:def}.

For each fixed graph there are finitely many admissible cuts. Each cut cost is linear in the weights, so the minimum is continuous. Approximation by nonnegative rational weights therefore extends the checked rational inequality to real weights. Linearity then gives validity throughout the cone.

\section{How many independent stars give equality?}\label{sec:rank}

Fix $Q=Q_r$. Call a star \emph{saturating} if $Q(S_w)=0$. Write $\langle D,S\rangle$ for evaluation of a coefficient vector $D$ on $S$, with the empty coordinate always omitted. The following statement is the discrete part of the rank argument.

\begin{proposition}\label{prop:integer}
Suppose $D$ has integer coefficients and vanishes on every saturating star with $w\in\mathbb Z_{\geq0}^{P}$. Then $D=D(C4)\,Q$, where $D(C4)$ denotes the coefficient at the set $C4$.
\end{proposition}

\subsection{Parity coordinates}

For a nonempty even set $M\subseteq P$ put $W_M(X)=\mathbf 1_{\{|X\cap M|\text{ odd}\}}$. Each nonempty subset of $[N]$ has exactly one even extension to $P$. The functions $1-2W_M$ restricted to $[N]$ are thus the nonconstant Walsh characters. Orthogonality, after adjoining the constant character, shows that the $W_M$ form a basis for vectors with empty coordinate zero.

For two sites $W_M=K_M$. Substitution in~\eqref{eq:def} gives $Q(K_M)=0$ for every such pair and
\[
 Q(K_{\{1,2,6,O\}})=4,\qquad
 Q(W_H)=-4,\qquad H=\{1,2,3,5\}.
\]
The pair calculation uses only the roles of the sites as described below. Put
\[
 R=4D+\langle D,W_H\rangle Q.
\]
Then $R$ vanishes on all saturating stars and on $W_H$. We show that $R$ annihilates each $W_M$.

\subsection{A star with one heavy arm}

Let $|M|=m\geq4$ and $h\in M$. Give $h$ weight $m-3$, the other sites of $M$ weight one, and all remaining labels weight zero. Denote the resulting entropy by $F(M,h)$. If $s$ light arms lie opposite $h$ in the cut, its value is
\[
 \min\{s,2m-4-s\}=s-2\mathbf 1_{\{s=m-1\}}.
\]
Since $s=\sum_{i\in M\setminus\{h\}} W_{\{i,h\}}(X)$, a sufficient condition for saturation is that no argument of $Q$ isolates $h$ from the other sites of $M$.

The exceptional indicator is supported on just two complementary patterns on $M$. Its Walsh expansion gives
\begin{equation}\label{eq:flower}
 F(M,h)=\sum_{i\in M\setminus\{h\}} W_{\{i,h\}}
 +2^{3-m}\!\!\sum_{\substack{\varnothing\ne T\subseteq M\\ |T|\ \mathrm{even}}}
 (-1)^{\mathbf 1_{\{h\in T\}}} W_T .
\end{equation}
Indeed, the two patterns contribute the same sign to each even character and cancel on odd characters. Substituting $1-2W_T$ gives~\eqref{eq:flower}. For even $m$ the coefficient of $W_M$ is nonzero. For odd $m$ all $m$ coefficients of size $m-1$ are nonzero. Thus a saturating star gives an equation for the last unknown parity evaluation of the largest size, once the smaller ones are known.

\subsection{The finite checks}

We describe which finite assertions the Lean proof uses and how they exhaust the possible supports. The tables themselves are part of the proof files.

\paragraph{Six base parties and the purifier.}
These seven labels support $\binom74+\binom76=42$ parity sets of size at least four. The module \code{BaseG1} supplies 41 saturating stars. We extend each by zero on every ladder site. Its evaluation is unchanged because each step in~\eqref{eq:def} then contributes zero. After eliminating pairs and adding the condition on $W_H$, the resulting integer system for the 42 evaluations has a matrix $A_*$ with a checked multiplier $B_*A_*=12I$. Hence all 42 evaluations vanish.

\paragraph{Four selected sites.}
In an increasing list of selected sites, record the six base labels individually, the purifier separately and each ladder site by its chain. A step changing an unselected site cancels. For a selected site one can determine the other memberships from the order and the chain labels, with one exception. In the three-ladder case we must distinguish $b_t,c_t$ from $b_t,c_u$ with $u>t$. The former are consecutive integers. For each adjacent pair of the relevant types we record whether the two indices differ by one. This suffices to recover the restricted terms, including the two ends of a partial block.

For a four-set $M$ the unit star satisfies
\[
 2K_M=\sum_{\{i,j\}\subseteq M}W_{\{i,j\}}-W_M.
\]
Hence a saturating unit star gives the desired vanishing immediately. The other cases use the base calculation or an extra base label $q$ (possibly $O$). In the latter case the certificate supplies a saturating $F(M\cup\{q\},h)$ and a strictly smaller rank for each of the other four-sets in its expansion. Equation~\eqref{eq:flower} then gives $\langle R,W_M\rangle=0$ by induction on this rank. The same restriction of~\eqref{eq:def} gives the possible unit-star values $0,2,4$.

\paragraph{Six or more selected sites.}
Along the $a$ and $c$ chains each argument of~\eqref{eq:def} has a nondecreasing membership indicator. Along the $b$ chain the indicator is nonincreasing. Given three selected sites of one chain, the middle site cannot differ from both others. Taking it for $h$ gives a saturating $F(M,h)$.

This settles any support containing three sites of a chain, by~\eqref{eq:flower} and induction on $m$. In the remaining supports there are at most two sites per chain. Including the base and the purifier gives at most $7+2r$ sites, independently of $k$. The finite checks record the selected base labels, whether $O$ is present and the counts per chain. When those data alone do not decide the test, they also use the ordered chain labels and adjacency information. For each admissible even support they give either an arm that no term isolates, or a six-set $M$ without label 5 for which $F(M\cup\{5\},5)$ saturates. In the second case the other six-sets in~\eqref{eq:flower} all contain 5. We therefore process the six-sets containing 5 first. Induction on even cardinality now proves the vanishing for all larger supports.

This proves $R=0$ by the parity basis. Evaluating at the unit coefficient $C4$ and using $4D=-\langle D,W_H\rangle Q$ proves Proposition~\ref{prop:integer}.

\subsection{From integer annihilators to a real facet}

Choose a maximal linearly independent subset of the saturating integer star vectors over $\mathbb Q$. This takes at most $d$ choices. Write the vectors as the rows of an integer matrix $A$. Every rational null vector of $A$ annihilates all saturating integer stars. Clearing denominators and applying Proposition~\ref{prop:integer} gives $\ker_{\mathbb Q}A=\mathbb Q Q$. Thus $A$ has rank $d-1$. Its rank over $\mathbb R$ is the same, since it is determined by the nonzero minors.

All these rows lie in the exposed face $Q=0$. The star on $\{1,2,6,O\}$ has value four, so adjoining it gives $d$ independent vectors in the cone. The cone is full dimensional and the face has dimension $d-1$. This proves Theorem~\ref{thm:main-facets}. The argument permits missing arms throughout. It makes no claim that stars with every arm strictly positive suffice.

\section{What distinguishes the families?}\label{sec:classification}

Permuting $P$ permutes the unordered complementary pairs $\{X,P\setminus X\}$. Choosing the member without $O$ simply restores the physical coordinates. In particular a permutation acts on coefficient vectors by reordering entries. If two primitive integer vectors are proportional by a positive real number, comparison at one nonzero entry shows that the factor is rational. Write it in lowest terms. Its denominator divides every entry of the first vector and its numerator divides every entry of the second, so it is one. This explains the two positive integer multipliers in the Lean formulation.

For $k\leq2$ the two chain assignments in~\eqref{eq:def} agree. For $k\geq3$, the first family has a positive coefficient at $34$. In the second family every positive argument contains at least three labels and excludes at least three. Among the positive base terms only $C4$ has a two-label trace, and it now also contains $c_0=9$. Each positive base term misses at least two of the six base labels as well as $O$. For the three types of positive steps, triples inside and outside the argument can be read off directly.
\[
\begin{array}{c|ccc}
 & a_t & b_t & c_t\\ \hline
 \text{inside}&2,3,4&2,5,6&1,2,4\\
 \text{outside}&1,7,O&1,3,4&3,9,O
\end{array}
\]
Neither complementing nor permuting can turn such a set into a two-label set. This proves the separation in Theorem~\ref{thm:main-separation}. The four-arm calculation also excludes equivalence to any primitive integer inequality taking a value above four on such a star.

\begin{table}[htbp]
\centering
\caption{Numbers of four-arm unit stars giving each value. The first four rows agree with Dayawansa~\cite[Table~5]{Dayawansa:2026hec}. Each triple sums to $\binom{N+1}{4}$.}
\label{tab:k4-spectra}
\begin{tabular}{@{}r@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
&\multicolumn{3}{c}{$Q_2$}&\multicolumn{3}{c}{$Q_3$}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$N$&0&2&4&0&2&4\\ \midrule
6 & 16 & 16 & 3 & 16 & 16 & 3\\
7 & 39 & 25 & 6 & 39 & 25 & 6\\
8 & 73 & 44 & 9 & 73 & 44 & 9\\
9 & 137 & 58 & 15 & 126 & 72 & 12\\
10 & 223 & 88 & 19 & 218 & 92 & 20\\
11 & 358 & 109 & 28 & 329 & 141 & 25\\
12 & 530 & 152 & 33 & 491 & 192 & 32\\
\bottomrule
\end{tabular}
\end{table}
\section{A tripartite identity for the two-ladder family}

For disjoint blocks $X,Y,Z,W$ define the negative conditional tripartite information~\cite{Hubeny:2026vlk} by
\begin{align*}
 T(X,Y,Z\mid W)={}&S(XYW)+S(XZW)+S(YZW)+S(W)\\
                  &-S(XW)-S(YW)-S(ZW)-S(XYZW).
\end{align*}
Omit the conditioning bar when $W$ is empty. For the two ladders write $U=U_0$, $V=V_k$ and $a=|U|$. The following identity holds for any set function with $S(\varnothing)=0$.
\begin{align*}
 Q_2(S)={}&T(3,4,6U)+T(1B,4,5\mid 6U)+T(1B,36,5\mid U)\\
 &+T(1,B,6\mid 5U)+T(A,B,346)\\
 &+\mathbf 1_{\{k\geq1\}}T(25,346,U)+\mathbf 1_{\{k\geq2\}}T(6,U,V\mid 25)\\
 &+\sum_{0\leq j<a-1}T(34,U_{j+1},b_j\mid 56P_j).
\end{align*}
To check the last line, expand each summand and use $P_{j+1}=P_j b_j$. The terms involving only $56P_j$ and $3456P_j$ telescope. The remaining terms and the two boundary terms give the step differences in~\eqref{eq:def} after combining with the first five summands. The checked integer identity holds on each coordinate indicator and hence also for real set functions. This expression uses five terms for $k=0$, six for $k=1$ and $6+\lceil k/2\rceil$ for $k\geq2$.

Monogamy of holographic mutual information~\cite{Hayden:2011ag} gives the sign of the unconditioned expression. Conditioning changes the question. Take $X,Y,Z,W$ to be the four individual leaves of a unit star. The four positive terms sum to four and the four subtracted terms sum to six. Thus $T(X,Y,Z\mid W)=-2$. The identity describes the coefficients of $Q_2$. Validity follows from the contraction argument.

\section{Scope of the formal verification}\label{sec:verification}

The \proofhref{https://github.com/SamPetkov/hec-ladder-facets}{companion repository} contains the \code{HECK24} proofs in Lean~4.36.0~\cite{deMoura:2021lean4}, the verification logs and the code for Table~\ref{tab:k4-spectra}. The code numbers the physical parties from zero, so the printed label $i$ corresponds to $i-1$ in the code.

\begin{itemize}
\item The modules \code{Family2Ladder} and \code{Family3Ladder} check the boundary assignments, rational validity, distinct terms, primitivity, pair and four-arm evaluations, and the integer annihilator result. The latter is named \code{family2\_hyperplane\_unique} or \code{family3\_hyperplane\_unique}.
\item \code{Separation} treats scaled permutations by testing integer-valued functions invariant under complementation and zero at the empty set. These include the indicator of each nontrivial complementary pair, which recovers the corresponding coefficient.
\item \code{Main} combines the two discrete facet criteria and the equivalence threshold. The tripartite identity is checked separately in \code{family2\_tripartite\_form}.
\end{itemize}

We rebuilt the project from source with an empty build directory. All 24 build steps completed, with 357 warnings. The kernel checker replayed all 11 project modules. The 35 queries in \code{AxiomCheck.lean} reported no axioms beyond propositional extensionality, classical choice and quotient soundness.

The passage to real edge weights, the rank argument over $\mathbb R$ and the reduction of real rescaling to integer multipliers are given here in the text. A separate calculation in \code{check\_formulas.py} enumerates the four-arm stars in Table~\ref{tab:k4-spectra} and compares the two-ladder coefficients with the tripartite expression for $6\leq N\leq12$. These finite tests check the transcription of the formulas.

\paragraph{Acknowledgements.}
Gemini and OpenAI Codex assisted with the proofs, Lean formalization, numerical checks and writing.

\bibliographystyle{unsrt}
\bibliography{references}

@article{Ryu:2006bv,
    author = "Ryu, Shinsei and Takayanagi, Tadashi",
    title = "{Holographic derivation of entanglement entropy from AdS/CFT}",
    eprint = "hep-th/0603001",
    archivePrefix = "arXiv",
    doi = "10.1103/PhysRevLett.96.181602",
    journal = "Phys. Rev. Lett.",
    volume = "96",
    pages = "181602",
    note = "\href{https://arxiv.org/abs/hep-th/0603001}{arXiv:hep-th/0603001}",
    year = "2006"
}

@article{Bao:2015bfa,
    author = "Bao, Ning and Nezami, Sepehr and Ooguri, Hirosi and Stoica, Bogdan and Sully, James and Walter, Michael",
    title = "{The Holographic Entropy Cone}",
    eprint = "1505.07839",
    archivePrefix = "arXiv",
    doi = "10.1007/JHEP09(2015)130",
    journal = "JHEP",
    volume = "09",
    pages = "130",
    note = "\href{https://arxiv.org/abs/1505.07839}{arXiv:1505.07839}",
    year = "2015"
}

@article{HernandezCuenca:2019wgh,
    author = "Hern{\'a}ndez Cuenca, Sergio",
    title = "{Holographic entropy cone for five regions}",
    eprint = "1903.09148",
    archivePrefix = "arXiv",
    doi = "10.1103/PhysRevD.100.026004",
    journal = "Phys. Rev. D",
    volume = "100",
    number = "2",
    pages = "026004",
    note = "\href{https://arxiv.org/abs/1903.09148}{arXiv:1903.09148}",
    year = "2019"
}

@article{Czech:2023xed,
    author = "Czech, Bart{\l}omiej and Shuai, Sirui and Wang, Yixu and Zhang, Daiming",
    title = "{Holographic entropy inequalities and the topology of entanglement wedge nesting}",
    eprint = "2309.15145",
    archivePrefix = "arXiv",
    doi = "10.1103/PhysRevD.109.L101903",
    journal = "Phys. Rev. D",
    volume = "109",
    number = "10",
    pages = "L101903",
    note = "\href{https://arxiv.org/abs/2309.15145}{arXiv:2309.15145}",
    year = "2024"
}

@article{Czech:2024rco,
    author = "Czech, Bart{\l}omiej and Liu, Yu and Yu, Bo",
    title = "{Two infinite families of facets of the holographic entropy cone}",
    eprint = "2401.13029",
    archivePrefix = "arXiv",
    doi = "10.21468/SciPostPhys.17.3.084",
    journal = "SciPost Phys.",
    volume = "17",
    number = "3",
    pages = "084",
    note = "\href{https://arxiv.org/abs/2401.13029}{arXiv:2401.13029}",
    year = "2024"
}

@article{Bao:2024vmy,
    author = "Bao, Ning and Furuya, Keiichiro and Naskar, Joydeep",
    title = "{A framework for generalizing toric inequalities for holographic entanglement entropy}",
    eprint = "2408.04741",
    archivePrefix = "arXiv",
    doi = "10.1007/JHEP10(2024)251",
    journal = "JHEP",
    volume = "10",
    pages = "251",
    note = "\href{https://arxiv.org/abs/2408.04741}{arXiv:2408.04741}",
    year = "2024"
}

@misc{Dayawansa:2026hec,
    author = "Dayawansa, Kanishka",
    title = "{An infinite family of superbalanced facets of the holographic entropy cone for every $N \ge 6$}",
    howpublished = "Hexagon \href{https://hexagonmath.org/2612.01909v1}{2612.01909v1}. \proofhref{https://github.com/KDayawansa/hec-facet-family}{Proof files}",
    month = dec,
    year = "2026"
}

@article{He:2019ttu,
    author = "He, Temple and Headrick, Matthew and Hubeny, Veronika E.",
    title = "{Holographic Entropy Relations Repackaged}",
    eprint = "1905.06985",
    archivePrefix = "arXiv",
    doi = "10.1007/JHEP10(2019)118",
    journal = "JHEP",
    volume = "10",
    pages = "118",
    note = "\href{https://arxiv.org/abs/1905.06985}{arXiv:1905.06985}",
    year = "2019"
}

@article{He:2020xuo,
    author = "He, Temple and Hubeny, Veronika E. and Rangamani, Mukund",
    title = "{Superbalance of holographic entropy inequalities}",
    eprint = "2002.04558",
    archivePrefix = "arXiv",
    doi = "10.1007/JHEP07(2020)245",
    journal = "JHEP",
    volume = "07",
    pages = "245",
    note = "\href{https://arxiv.org/abs/2002.04558}{arXiv:2002.04558}",
    year = "2020"
}

@article{Hernandez-Cuenca:2023iqh,
    author = "Hern{\'a}ndez-Cuenca, Sergio and Hubeny, Veronika E. and Jia, Frederic",
    title = "{Holographic Entropy Inequalities and Multipartite Entanglement}",
    eprint = "2309.06296",
    archivePrefix = "arXiv",
    doi = "10.1007/JHEP08(2024)238",
    journal = "JHEP",
    volume = "08",
    pages = "238",
    note = "\href{https://arxiv.org/abs/2309.06296}{arXiv:2309.06296}",
    year = "2024"
}

@book{DezaLaurent:1997,
    author = "Deza, Michel Marie and Laurent, Monique",
    title = "{Geometry of Cuts and Metrics}",
    series = "Algorithms and Combinatorics",
    volume = "15",
    publisher = "Springer",
    address = "Berlin",
    doi = "10.1007/978-3-642-04295-9",
    note = "\href{https://doi.org/10.1007/978-3-642-04295-9}{Publisher version}",
    year = "1997"
}

@misc{Hubeny:2026vlk,
    author = "Hubeny, Veronika E. and Liu, Yu",
    title = "{Tripartite Form Universality in Holographic Entropy Inequalities}",
    eprint = "2609.22504",
    archivePrefix = "arXiv",
    primaryClass = "hep-th",
    month = sep,
    note = "\href{https://arxiv.org/abs/2609.22504}{arXiv:2609.22504}",
    year = "2026"
}

@article{Hayden:2011ag,
    author = "Hayden, Patrick and Headrick, Matthew and Maloney, Alexander",
    title = "{Holographic Mutual Information is Monogamous}",
    eprint = "1107.2940",
    archivePrefix = "arXiv",
    doi = "10.1103/PhysRevD.87.046003",
    journal = "Phys. Rev. D",
    volume = "87",
    number = "4",
    pages = "046003",
    note = "\href{https://arxiv.org/abs/1107.2940}{arXiv:1107.2940}",
    year = "2013"
}

@inproceedings{deMoura:2021lean4,
    author = "de Moura, Leonardo and Ullrich, Sebastian",
    title = "{The Lean 4 Theorem Prover and Programming Language}",
    booktitle = "{Automated Deduction -- CADE 28}",
    series = "Lecture Notes in Computer Science",
    volume = "12699",
    pages = "625--635",
    publisher = "Springer",
    doi = "10.1007/978-3-030-79876-5_37",
    note = "\href{https://doi.org/10.1007/978-3-030-79876-5_37}{Publisher version}",
    year = "2021"
}
\end{document}